\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[width=151mm,height=231mm,headheight=14pt,headsep=8mm,footskip=11mm]{geometry}
\usepackage[unicode,bookmarksopen=true]{hyperref}
\definecolor{ink}{HTML}{163C54}
\definecolor{sea}{HTML}{006864}
\hypersetup{colorlinks=true,linkcolor=ink,citecolor=sea,urlcolor=sea,
 pdfauthor={Rui Hao},pdfsubject={Complex Geometry of Integers}}
\numberwithin{equation}{section}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}

\newcommand{\ii}{\mathrm i}
\newcommand{\ee}{\mathrm e}

\newcommand{\dd}{\,\mathrm d}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\author{Rui Hao}
\date{}
\dedicatory{\upshape This is the sixty-first paper in the series \emph{Complex Geometry of Integers}.}
\newcommand{\B}{\mathcal B}
\newcommand{\D}{\mathbb D}
\newcommand{\pv}{\operatorname{pv}}
\newcommand{\ars}{\operatorname{arsinh}}
\newcommand{\rvar}{\varrho}
\newcommand{\wh}{\widehat}

\newcommand{\bk}{\mathbf K}
\newcommand{\mylink}[1]{\href{https://hexagonmath.org/#1}{Hexagon #1}}
\hypersetup{pdftitle={CGI 61 — Sharp Quadrature Errors and the Cost of Equally Spaced Sampling for Analytic Functions}}
\title[CGI 61 --- Sharp quadrature errors]{CGI 61 --- Sharp Quadrature Errors and the Cost of\\
Equally Spaced Sampling for Analytic Functions}

\begin{document}
\begin{abstract}
We determine the asymptotic minimax error of integrating a weighted bounded
analytic function on a strip from \(n\) exact real samples. For a weight
asymptotic to \(c\exp(-V)\) at both ends, the error is equivalent to
\(4cL_n\exp(-M_n)\). A scalar minimization gives both the endpoint
\(L_n\) and the level \(M_n\). We evaluate the level for power and
double exponential decay and obtain the sharp universal exponents
in the problem of Goda, Kazashi and Tanaka. For integration along a
diameter of the unit disk the error is asymptotic to
\(8\pi\sqrt n\exp(-\pi\sqrt n)\). At \(400\) samples, equal spacing in the
strip coordinate increases the minimax error by a factor greater
than \(135\). Equal-mass cells give the asymptotic upper
bound. A reflection identity on an annulus whose inner radius tends
to one gives the matching lower bound for arbitrary nodes.
\end{abstract}
\maketitle

\section{The minimax error}\label{s:main}
Consider the integral \(\int_{-1}^1 h(u)\dd u\) for functions analytic
on the unit disk with \(\|h\|_\infty\le1\). With \(400\) exact
function values, the choice of sampling sites changes the smallest
possible worst-case error by a factor greater than \(135\).
Set \(u=\tanh x\) and denote the minimax error with free sites by
\(E_n^{\rm disk}\). For \(U_n^{\rm disk}\), restrict the sites on
the zero input to a grid of \(n\) equally spaced points in \(x\),
allowing any shift and any positive spacing.
Proposition~\ref{p:finite} gives
\[
 E_{400}^{\rm disk}<2.62\times10^{-25},\qquad
 U_{400}^{\rm disk}>3.54\times10^{-23},\qquad
 U_{400}^{\rm disk}>135\,E_{400}^{\rm disk}.
\]
These finite bounds follow from a product integral and rational
arithmetic. They require no asymptotic approximation.

Andersson and Bojanov \cite{AB} established the order
\(\sqrt n\,\ee^{-\pi\sqrt n}\) for the optimal quadrature error in
\(H^\infty\). See also Levin and Saff \cite[Theorem~4.2]{LSq}.
We determine the leading constant,
\begin{equation}\label{eq:disk}
 E_n^{\rm disk}\sim 8\pi\sqrt n\,\ee^{-\pi\sqrt n}.
\end{equation}
In strip coordinates an interval of length asymptotic to
\(\pi\sqrt n\) carries most of the error. The local mean of an
oscillating squared product contributes a factor of two.

\subsection{Information and weights}
Write \(D_d=\{z\in\C:|\operatorname{Im}z|<d\}\), \(d>0\), and
\(\lambda=\pi/(2d)\). For a positive continuous integrable weight
\(w\) on \(\R\) set
\[
 I_w(H)=\int_\R w(x)H(x)\dd x,\quad
 E_n(w)=\inf_{\mathcal A}\sup_{\|H\|_{H^\infty(D_d)}\le1}
       |I_w(H)-\mathcal A(H)|.
\]
An algorithm \(\mathcal A\) uses at most \(n\) exact real-site
values of \(H\). It is deterministic and may choose sites
adaptively and use a nonlinear output. Reading \(wH\) at these
sites gives the same information. If \(w\) extends to a zero-free
analytic weight \(\omega\), the class of functions \(f=\omega H\)
is the weighted Hardy ball. Our argument for free nodes uses only
the real weight. It also applies to the subclass real on \(\R\).

For \(\beta>0\) we use the fields
\begin{equation}\label{eq:fields}
 V(x)=
 \begin{cases}
  \beta\sqrt{1+x^2} & \text{for }\rho=1,\\
  (\beta |x|)^\rho & \text{for }\rho>1,\\
  2\beta\cosh(\gamma x) & \text{for }0<\gamma\le\lambda .
 \end{cases}
\end{equation}
We call the first two cases single exponential (SE) and the last
double exponential (DE). Smoothing the linear
field at the origin leaves its tail equivalent unchanged. Put
\begin{align}
 K(x)&=-2\log|\tanh(\lambda x/2)|,\qquad K(0)=+\infty,\notag\\
 D_L(x)&=\left(1-\frac{\sinh^2(\lambda x)}{\sinh^2(\lambda L)}\right)^{-1/2}
       \quad(|x|<L),\qquad Z_L=\int_0^L D_L(x)\dd x,\label{eq:DL}\\
 \mathcal M_n(L)&=\frac{1}{Z_L}\int_0^L (V(x)+nK(x))D_L(x)\dd x .
 \label{eq:level}
\end{align}

\begin{thm}\label{thm:pref}
For every integer \(n\ge1\), \(\mathcal M_n\) has a unique minimum
\(M_n\) at \(L_n>0\). If \(w(x)\ee^{V(x)}\to c\in(0,\infty)\) as
\(|x|\to\infty\), then
\begin{equation}\label{eq:sharp}
 E_n(w)\sim 4c L_n\ee^{-M_n}.
\end{equation}
If \(w\asymp\ee^{-V}\), then \(E_n(w)\asymp L_n\ee^{-M_n}\).
The constants implicit in \(\asymp\) are independent of \(n\).
\end{thm}

\begin{cor}\label{cor:rates}
In the SE case let
\[
 R_0=\left(\frac{(\rho+1)\pi d n}{\rho\beta^\rho}\right)^{1/(\rho+1)},
 \qquad M_0=(\beta R_0)^\rho.
\]
Then \(L_n\sim R_0\). For \(\rho=1\) we have \(M_n=M_0+o(1)\), and
for \(\rho>1\),
\begin{equation}\label{eq:SE}
 M_n=M_0-\frac{d^2}{6}\rho\beta^\rho R_0^{\rho-2}
                    +O(R_0^{\rho-3}).
\end{equation}
In particular, \(w(x)\sim c\exp(-\beta^2x^2)\) gives
\(E_n(w)\sim4c R_0\exp(-M_0+d^2\beta^2/3)\).

In the DE case let
\[
 \tau=\gamma/\lambda,\qquad a_n=\pi d\gamma n,\qquad
 b=\beta\,\frac{\Gamma(1+\tau/2)^2}{\Gamma(1+\tau)}.
\]
With \(W>0\) the inverse of \(u\mapsto u\ee^u\) on \((0,\infty)\),
\begin{equation}\label{eq:DE}
 L_n\sim\frac{\log n}{\gamma},\qquad
 M_n=\frac{a_n}{W(a_n/(\ee b))}+o(1).
\end{equation}
Thus \(w(x)\sim c\exp(-\beta\ee^{\gamma|x|})\) gives
\[
 E_n(w)\sim\frac{4c}{\gamma}\log n\,
 \exp\left(-\frac{a_n}{W(a_n/(\ee b))}\right).
\]
\end{cor}

The powers in \eqref{eq:SE} matter at the level of relative error.
For \(\rho\ge3\) the remainder need not tend to zero. Formula
\eqref{eq:level} retains the full exponent for all \(\rho\).
For \eqref{eq:disk} take \(d=\pi/4\) and
\(w(x)=\operatorname{sech}^2 x\sim4\ee^{-2|x|}\).
Then \(R_0=\pi\sqrt n/2\) and \(M_0=\pi\sqrt n\).

\subsection{Universal bounds and prior work}
Goda, Kazashi and Tanaka \cite[Remark 4.2]{GKT} asked for an
improvement of the universal lower bounds of Sugihara \cite{Sug}.
Their question concerns all rules. Bounds for a prescribed set
of nodes use additional information.
In the notation of \cite[Definition 2.4]{GKT}, our conclusions give
\begin{align}
 -\log E_n(w)&\sim \big((1+1/\rho)\pi d\beta n\big)^{\rho/(\rho+1)}
     &&\text{if } w\asymp\exp(-(\beta|x|)^\rho),\label{eq:coarseSE}\\
 -\log E_n(w)&=\frac{\pi d\gamma n}{\log n-\log\log n+O(1)}
     &&\text{if } c_1\ee^{-\beta_1\ee^{\gamma|x|}}\le w(x)
                 \le c_2\ee^{-\beta_2\ee^{\gamma|x|}}.
 \label{eq:coarseDE}
\end{align}
Here \(0<\beta_2\le\beta_1\), \(c_1,c_2>0\), and
\(0<\gamma\le\lambda\). The second formula follows by comparison
with the two model weights in the variational formula below.
In \cite[(2.1)]{GKT} the coefficient inside the power, after
factoring out \(\pi d\beta n\), is \(2(2/(\rho+1))^{1/\rho}\).
Its ratio to \(1+1/\rho\) equals one at \(\rho=1\) and has positive
logarithmic derivative \(\rho^{-2}\log((\rho+1)/2)\) for
\(\rho>1\). Thus the SE improvement in the leading exponent is
strict for \(\rho>1\). For \(\rho=1\) the earlier lower bound
already gives the correct order including the polynomial factor.
In \cite[(2.2)]{GKT} the DE numerator is \(2\pi d\gamma n\).
Equation \eqref{eq:coarseDE} identifies the sharp numerator and
the next logarithmic term in the denominator.

The minimum of an integral of a squared Blaschke product is a
classical formulation of optimal quadrature
\cite{Os,TOS,HT}. Our finite-sample argument records exactly
which nodes permit the use of this representation. Potential
theory already plays a central role in \cite{TOS,HT}.
Levin and Saff studied asymptotics of minimal Blaschke products
and rates for Hardy-space quadrature \cite{LS,LSq}.
Baratchart, Prokhorov and Saff studied minimal products and
Markov functions \cite{BPS}. For the disk, uniqueness of the
optimal nodes and weights at fixed \(n\) is treated in \cite{RH}.
The issue here is the leading constant as the two ends of the
support in disk coordinates approach the unit circle. Our lower
bound uses the two boundary traces on a changing annulus.
Section~\ref{s:grid} gives a separate comparison with uniform grids.

\section{Reduction to a product integral}
Put \(b_y(z)=\tanh(\lambda(z-y)/2)\). The conformal coordinate
\(u=b_0(z)\) identifies \(D_d\) with \(\D\).
\begin{prop}\label{p:reduction}
For \(n\ge1\),
\begin{equation}\label{eq:var}
 E_n(w)=\min_{y_1,\ldots,y_n\in\R}
   \int_\R w(x)\prod_{j=1}^n b_{y_j}(x)^2\dd x.
\end{equation}
The minimum is attained at distinct sites and admits a positive
linear rule at those sites. Allowing complex sites leaves the
optimal error unchanged.
\end{prop}
\begin{proof}
Follow the algorithm on the input zero. If its sites are real, the
two functions \(\pm\prod_j b_{y_j}^2\) give identical data and
opposite integrals. We may complete any shorter list of sites.
For a complex site with disk coordinate \(a\), take the product of
the two disk factors with zeros \(a,\bar a\). On the real diameter
this gives
\[
 \left|\frac{u-a}{1-\bar a u}\right|^2
 \ge\left(\frac{u-\operatorname{Re}a}{1-u\operatorname{Re}a}\right)^2 .
\]
After clearing denominators the difference in the numerators is
\((\operatorname{Im}a)^2(1-u^2)(1+u^2-2u\operatorname{Re}a)\).
This proves the lower bound in both settings.

Let \(\mu\) be the image of \(w(x)\dd x\) and write
\(B(u)=\prod_j(u-u_j)/(1-u_ju)\), where \(u_j=b_0(y_j)\).
Dominated convergence gives a minimum of \(\int B^2\dd\mu\)
on \([-1,1]^n\). Moving an endpoint into the interior strictly
improves the integral. At a double site, use a real disk
automorphism to move the site to zero, with real coordinate \(v\).
Splitting the pair to \(\pm h\) changes \(v^4\) to
\(((v^2-h^2)/(1-v^2h^2))^2\). Its derivative in \(h^2\) at zero
is \(-2v^2(1-v^4)\). The derivative is bounded for small \(h\),
and its integral with the other squared factors is negative.

Set \(C(z,u)=(1-u^2)/((z-u)(1-uz))\). At a minimum,
differentiation in \(u_j\) gives
\[
 \int B(u)^2 C(u_j,u)\dd\mu(u)=0 .
\]
For a function \(h\) analytic near the closed disk and bounded by
one there, consider
\[
 \frac{B(u)^2}{2\pi\ii}\int_{|z|=1}
       \frac{h(z)}{B(z)^2} C(z,u)\dd z .
\]
Its absolute value is at most \(B(u)^2\), since \(zC(z,u)\) on
the circle is the Poisson kernel. The residue at \(u\) contributes
\(h(u)\). At \(u_j\) all terms involving \(C(u_j,u)\), including
the derivative observation, vanish after integration against
\(\mu\). The remaining terms give the error of a rule with weights
\[
 -\frac{1}{B'(u_j)^2}\int B(u)^2\partial_z C(u_j,u)\dd\mu(u)>0.
\]
Indeed the numerator of \(-\partial_z C\) has the sign of
\(1-2uu_j+u^2>0\). Apply this calculation to \(h(rz)\) and
let \(r\uparrow1\) for a general member of the unit ball.
\end{proof}

A trial product bounds the minimum in \eqref{eq:var} from above.
Attainment of the corresponding integral by a rule at the trial
sites would require a separate argument.

\section{The equilibrium measure}\label{s:equil}
We use the convolution on \(\R\). For \(s>0\) set
\[
 X=\sinh(\lambda x),\qquad
 \dd\mu_s(x)=\frac{\mathbf1_{\{|X|<s\}}}{\pi\sqrt{s^2-X^2}}\dd x,
 \qquad H_s=K*\mu_s .
\]
In this notation the density is zero off its indicated interval.

\begin{lem}\label{l:layer}
The continuous even function \(H_s\) is constant on \(|X|\le s\).
For \(X>s\) it satisfies \(H_s'(x)=-2/\sqrt{X^2-s^2}\).
\end{lem}
\begin{proof}
Pair \(t\) and \(-t\) in the derivative of the convolution.
Using \(K'(x)=-2\lambda/\sinh(\lambda x)\) and
\(T=\sinh(\lambda t)\) gives
\[
 H_s'(x)=-2\pv\int_{-s}^s\frac{1}{X-T}
                 \frac{\dd T}{\pi\sqrt{s^2-T^2}} .
\]
The factor \(\cosh(\lambda t)\) in the paired sum cancels the
Jacobian. For an interior point, subtract the density at the point
on a small symmetric interval before differentiating the logarithmic
singularity. The ratio of the two transformed cutoffs tends to one.
The integral is zero inside and \(1/\sqrt{X^2-s^2}\) on the right
before multiplication by \(-2\), by \(T=s\cos\theta\) and the
half-angle substitution. A logarithmic singularity integrated
against an inverse square root has a continuous potential even at
the endpoint. For instance the contribution within distance
\(\eta\) of the endpoint there is \(O(\sqrt\eta(1+|\log\eta|))\),
uniformly for arguments within \(2\eta\). The exterior derivative
is locally integrable up to that endpoint.
\end{proof}

Let \(A=\sinh(\lambda L)\) and define, for \(t,s>0\),
\begin{align}
 F(t)&=V'(\ars(t)/\lambda),&
 G(s)&=\frac1\pi\int_0^s\frac{tF(t)}{\sqrt{s^2-t^2}}\dd t,\notag\\
 \rvar_L(x)\dd x&=\int_0^A \dd\mu_s(x)G'(s)\dd s .
 \label{eq:mixture}
\end{align}
Here and below we also use \(\rvar_L\) for the corresponding
measure under convolution. Since \(F(0)=0\), changing the order
of integration in \(G\) gives
\[
 G'(s)=\frac{s}{\pi}\int_0^s\frac{F'(t)}{\sqrt{s^2-t^2}}\dd t>0,
 \qquad
 2\int_0^X\frac{G'(s)}{\sqrt{X^2-s^2}}\dd s=F(X).
\]
The inner integral for the second equality is
\(\int_t^X s\,\dd s/\sqrt{(X^2-s^2)(s^2-t^2)}=\pi/2\).
For \(1<\rho<2\) the singularity of \(F'\) at zero is integrable.
All interchanges in this inversion involve nonnegative functions.

\begin{lem}\label{l:density}
The mass of \(\rvar_L\) increases continuously and strictly from zero
to infinity. For \(h=L-|x|>0\) and large \(L\), uniformly on the support,
\begin{equation}\label{eq:density}
 \rvar_L(x)\asymp
 \begin{cases}
   L^{\rho-1}\sqrt{h(1+h)} & \text{\rm(SE)},\\
   \ee^{\gamma L}\min(1,\sqrt h) & \text{\rm(DE)} .
 \end{cases}
\end{equation}
On \(\delta L\le |x|\le(1-\delta)L\) for fixed \(0<\delta<1/2\),
its minimum tends to infinity and
\(|\rvar_L'|\le C_\delta\rvar_L\).
\end{lem}
\begin{proof}
The fields in \eqref{eq:fields} satisfy
\(F(s/2)\asymp F(s)\) and \(0\le sF'(s)\le C F(s)\).
Writing \(t=sv\) in \(G\) and differentiating gives
\(G'(s)\asymp F(s)\). Thus
\[
 \rvar_L(x)=\frac1\pi
      \int_{|X|}^A\frac{G'(s)}{\sqrt{s^2-X^2}}\dd s .
\]
On putting \(s=\sinh(\lambda u)\), the integrand including the
Jacobian for \(u\ge2\) is comparable to
\(V'(u)(1+(u-|x|)^{-1/2})\). The part with \(u<2\) stays bounded. Near zero \(G'(s)=O(s^\eta)\) for some \(\eta>0\), and one can
split the integral at \(2|X|\). For SE integrate over the final
half of the available \(u\)-interval for a lower bound and use
\(V'(u)\lesssim L^{\rho-1}\) for the upper bound. For DE keep
the last \(\min(h,1)\) units for the lower bound. For \(h>1\)
split the upper integral at \(u=L-h/2\) and use exponential decay
in \(L-u\) on the first part. This proves \eqref{eq:density}.
Consequently the mass is comparable to \(L^{\rho+1}\) or
\(L\ee^{\gamma L}\), respectively. The mixture in
\eqref{eq:mixture} proves the remaining mass assertions, since
\(\mu_s(\R)\le1/\lambda\).

Differentiating the explicit fields gives
\(|tF''(t)|\le C F'(t)\). The formula for \(G'\), with
\(t=s\sin\theta\), gives \(|sG''(s)|\le C G'(s)\).
In the formula for \(\rvar_L\) put \(s=|X|\cosh v\).
On the indicated interior intervals the derivative of the upper
limit \(\operatorname{arcosh}(A/|X|)\) is bounded. Its contribution
is \(O(G'(A))=O_\delta(\rvar_L(x))\) by \eqref{eq:density}.
The derivative inside the integral has the same bound.
\end{proof}

Choose \(L\) so that the mass equals \(n\), and put
\(\rvar=\rvar_L\). Integrate the exterior derivative in
Lemma~\ref{l:layer} first and then interchange the nonnegative
integrals for the drop of the potential. For \(x>0\),
\[
 -(K*\rvar)'(x)=2\int_0^{\min(X,A)}
                   \frac{G'(s)}{\sqrt{X^2-s^2}}\dd s .
\]
Abel inversion now gives, for a constant \(M\),
\begin{equation}\label{eq:equil}
 V+K*\rvar=M\quad (|x|\le L),\qquad
 V+K*\rvar>M\quad (|x|>L),
\end{equation}
with strict increase in \(|x|\) outside. For \(R>0\), normalize
\(\mu_{\sinh(\lambda R)}\) to a probability \(P_R\) with density
\(D_R/(2Z_R)\). Its potential is maximal on \([-R,R]\).
Consequently
\[
 M\le\int(V+K*\rvar)\dd P_R
       \le \int V\dd P_R+n(K*P_R)(0)=\mathcal M_n(R).
\]
At \(R=L\) both inequalities are equalities. For \(R>L\) the
first is strict and for \(R<L\) the second is strict. This proves
the minimum assertion in Theorem~\ref{thm:pref} and identifies
\(L=L_n,\ M=M_n\). Write \(Z=Z_L\) in the sequel.

\section{Discrete trial products}\label{s:upper}
Divide \([-L,L]\) into consecutive cells \(I_j\) of
\(\rvar\)-mass one and put
\[
 y_j=\int_{I_j}t\rvar(t)\dd t,\qquad
 P(x)=\sum_{j=1}^n K(x-y_j),\qquad p(x)=\int_{-L}^x\rvar(t)\dd t
 \quad (|x|\le L).
\]
We use \(P\) on all of \(\R\).
\begin{lem}\label{l:cells}
For a constant independent of \(n\) and \(x\),
\begin{equation}\label{eq:cell}
 (K*\rvar)(x)-P(x)\le C\qquad(x\in\R).
\end{equation}
\end{lem}
\begin{proof}
By \eqref{eq:density}, \(\rvar\asymp B r(h)\) with \(B\)
independent of position, \(r\) nondecreasing and \(r(h)/h\)
nonincreasing. On any interval inside the support, \(h\) reaches
at least half its maximum over at least half the length, by
concavity. Thus the supremum of the density is bounded by a fixed
multiple of its average. On a cell of length \(\ell\) we get
\(\rvar\le C/\ell\).

Let \(b\) be the distance from \(x\) to this cell.
For \(b\le\ell\), its contribution to \eqref{eq:cell} is bounded
above by a constant. If \(\ell\le1\), rescale distances by
\(\ell\) and cancel \(-2\log\ell\) on both sides. The remaining
logarithm is integrable against the bounded rescaled density, and
the rescaled distance to the centroid is at most two. If \(\ell>1\),
use \(K\in L^1(\R)\). For \(b>\ell\), Taylor expansion about
the centroid cancels the linear term. Since
\(|K''(u)|\le C/u^2\), the absolute error is at most
\(C(\ell/b)^2\).

On each half of the support number the whole cells inward from
the endpoint. Treat a cell crossing zero separately. With
\(\ell_i\) their lengths and \(u_i=\sum_{j\le i}\ell_j\),
the average estimate gives
\[
 i\asymp Bu_i r(u_i),\qquad
 \ell_i\asymp\frac{1}{B r(u_i)},\qquad
 c_*\le\ell_i/\ell_k\le C\sqrt{k/i}\quad(i\le k).
\]
The last upper bound follows from
\(r(u_k)/r(u_i)\le u_k/u_i\). Project \(x\) to the union of the
whole cells on the chosen half. This can only shorten distances.
Let the projection lie in cell \(k\), and write \(b_i\) for the
original distances. Count cell \(k\) and its neighbors at bounded
cost. Between \(k\) and any \(i>k+1\) all intervening cells have
length at least \(c_*\ell_i\). For \(k/2\le i<k-1\) they have
length comparable to \(\ell_i\). These two sums are bounded by
a multiple of \(\sum_{j\ge1}j^{-2}\), using the one-sided
estimate \(C\min(1,(\ell_i/b_i)^2)\). If \(i<k/2\), the intervening
length is at least \(c k\ell_k\) for large \(k\), so
\(\ell_i/b_i\le C/\sqrt{ik}\). The squared ratios in this last
range sum to \(O(\log(k+1)/k)\). This proves the claim.
\end{proof}

\begin{lem}\label{l:local}
For \(0<\delta<1/2\), uniformly on
\(J_\delta=\{x:\delta L\le |x|\le(1-\delta)L\}\),
\begin{equation}\label{eq:local}
 \exp((K*\rvar)(x)-P(x))=4\cos^2(\pi p(x))+o(1).
\end{equation}
\end{lem}
\begin{proof}
Put \(s=p(x)-\lfloor p(x)\rfloor\). In the mass coordinate
\(u=p(t)-\lfloor p(x)\rfloor\), first keep the cells in
\([-m,m]\) for a fixed positive integer \(m\).
On this window Lemma~\ref{l:density} gives
\(t-x=(u-s)(1+o(1))/\rvar(x)\) uniformly, since the window
shrinks in the real coordinate and the logarithmic derivative
of the density is bounded on a slightly larger interior region.
The rescaled centroids have positions
\(j+1/2-s+o(1)\), \(-m\le j<m\). In
\(K(v)=-2\log|v|+\text{constant}+O(v^2)\) the constant and
scale terms cancel. The exponential of the difference on this
window is
\[
 \exp\left(-2\int_{-m}^m\log|s-u|\dd u\right)
       \prod_{j=-m}^{m-1}|s-j-1/2|^2+o(1).
\]
The integral uses the uniform relative change of scale. Taking the
product before passing to the limit makes the estimate uniform
even at a centroid.

On \(J_\delta\) the cell counts to the center and to the nearest
endpoint are both bounded below by a positive multiple of \(n\).
For large fixed \(m\) the other cells on that half have \(b_i>\ell_i\).
The three sums in the preceding proof give a total absolute
error \(O(1/m)+o(1)\) there. All cell lengths are uniformly bounded
by \eqref{eq:density}. The opposite half and a possible central
cell contribute \(O_\delta(1/L)\), since their total length is at
most \(2L\) and they are at distance at least \(\delta L-O(1)\).

At \(s=0\) the unsquared absolute product is
\(\Gamma(m+1/2)^2/\pi\). Stirling's formula shows that the
displayed expression without its \(o(1)\) tends to four there.
The continuous logarithmic integral changes by \(O(1/m)\) on
\(0\le s\le1\). The ratio of the discrete products is
\[
 \prod_{j=0}^{m-1}\left(1-\frac{s^2}{(j+1/2)^2}\right)^2
 \longrightarrow \cos^2(\pi s)
\]
uniformly. Taking \(n\to\infty\) and then \(m\to\infty\) proves
\eqref{eq:local}.
\end{proof}

For a component \(I\) of \(J_\delta\), integration by parts gives
\[
 \left|\int_I\ee^{2\pi\ii p(x)}\dd x\right|
 \le\frac{1}{\pi\min_I\rvar}
       +\frac1{2\pi}\int_I\frac{|\rvar'|}{\rvar^2}\dd x=o(L).
\]
Thus the local factor in \eqref{eq:local} has mean \(2+o(1)\).
The tail hypothesis gives \(w\ee^V=c+o(1)\) there. On the
remaining \(4\delta L\) units of the support, \eqref{eq:cell}
and \eqref{eq:equil} bound the integrand \(w\ee^{-P}\) by
\(C\ee^{-M}\).

The right limit of \(-(K*\rvar)'\) at \(L\) is \(V'(L)\) by
the truncated Abel integral. For \(s,u>0\),
\(-K'(u+s)\le\ee^{-\lambda s}(-K'(u))\). Convexity of \(V\)
therefore gives \((V+K*\rvar)'(L+s)\ge V'(L)/2\) for
\(s\ge(\log 2)/\lambda\). This last bound stays uniformly positive
as \(n\) grows. The two tails contribute \(O(\ee^{-M})\) in all.
Use \eqref{eq:var} and let \(\delta\downarrow0\) to conclude that
\begin{equation}\label{eq:upper}
 \limsup_{n\to\infty}\frac{E_n(w)}{L\ee^{-M}}\le4c .
\end{equation}

\section{A lower bound on a shrinking annulus}\label{s:lower}
The local calculation used a particular choice of nodes. We now
recover the same factor two for arbitrary products. The argument
compares a slowly varying part of a trace with its reflection.

\subsection{A conformal coordinate}
Cut the disk along the image of \([-L,L]\). For a positive measure
\(\nu\) supported there in strip coordinates and of integer total
mass define
\[
 \B_\nu(z)=\exp\int\log b_t(z)\dd\nu(t).
\]
Choose the real logarithm to the right of the segment and continue
analytically. A circuit of the cut changes the integrated logarithm
by \(2\pi\ii\nu(\R)\), so the exponential is single-valued and
nonzero. We use \(\nu=\rvar\,\dd x\) and \(\nu=P_L\).
Their densities are bounded locally in the interior and at worst
of inverse square-root type at the endpoints. The same local
estimate as in Lemma~\ref{l:layer} gives continuous logarithmic
potentials. The two traces are
\[
 \B_{\nu,\pm}(x)=
 \exp\big(-\tfrac12(K*\nu)(x)\ \pm\ii\pi\nu([x,L])\big).
\]
In disk coordinates the factors extend across the outer circle for
each fixed \(L\). There \(\B_\nu\) has modulus one and winding
number \(\nu(\R)\).

By Lemma~\ref{l:layer}, \(\xi=\B_{P_L}\) has constant modulus
\(\ee^{-\alpha}\) on the cut, where
\[
 \alpha=\frac1{2Z}\int_0^L K(x)D_L(x)\dd x\asymp L^{-1}.
\]
Indeed, with \(h=L-|x|\),
\begin{equation}\label{eq:edge}
 1\le D_L(x)\le (1-\ee^{-2\lambda h})^{-1/2}.
\end{equation}
Hence \(Z=L+O(1)\), and the kernel integral stays between two
positive constants, since \(K\) is integrable and decreases
exponentially at infinity.

The modulus principle gives \(\ee^{-\alpha}<|\xi|<1\) inside the
cut disk. Every point in this annulus has exactly one inverse
image counted with multiplicity. In fact the outer circle winds
once around the point and the image of a sufficiently close
interior contour about the cut winds zero times. The argument
principle gives the assertion. Each bank of the cut maps
monotonically to a semicircle, and the two endpoints match.
The inverse thus has continuous boundary values on the two banks,
as is also seen by compactness and the one-to-one boundary
parametrization. On the outer circle the angular derivative is a
positive average of Poisson kernels, so the inverse is smooth there.
Normalized angular measure on the inner circle pulls back, with
both banks counted, to \(P_L\).

\subsection{The reflected trace}
Fix \(0<\eta<c\) and let \(B=\prod_{j=1}^n b_{y_j}\) for
arbitrary real \(y_j\), including sites outside \([-L,L]\).
Choose an integer \(k\ge0\), independent of \(n\) for large \(n\),
so that
\begin{equation}\label{eq:mask}
 S=b_{-L}b_L b_0^k,\qquad
 (c-\eta)D_L |S|^2 \ee^{-V}\le w\quad (|x|<L).
\end{equation}
Indeed, \(|b_{-L}b_L|\le\tanh(\lambda h/2)\) and
\eqref{eq:edge} give \(D_L|b_{-L}b_L|^2\le1\). This suffices on
the tails. On a fixed compact interval \(\max |b_0|<1\) and
\(\min w\ee^V>0\).

In the annulus write \(F=BS/\B_{\rvar\,\dd x}\). Its outer
trace \(u\) has modulus one and winding number \(k+2\).
Its inner trace \(v\), by \eqref{eq:equil}, satisfies
\begin{align}
 v&=B(x)S(x)\exp\big((M-V(x))/2-\ii\phi\big),&
 \phi&=\pm\pi\int_x^L\rvar(t)\dd t,\notag\\
 v&=\ee^{-2\ii\phi}\bar v,&
 \int_\R w(x)B(x)^2\dd x&\ge
 (c-\eta)\,2Z\ee^{-M}\|v\|_2^2 .
 \label{eq:trace}
\end{align}
The sign is chosen on each bank. The symmetry uses the reality of
\(BS\) on the segment. All circle norms use \(\dd\theta/(2\pi)\).

\begin{lem}\label{l:energy}
Along every sequence of products just described,
\(\displaystyle\liminf_{n\to\infty}\|v\|_2^2\ge2\).
\end{lem}
\begin{proof}
It suffices to treat indices for which \(\|v\|_2^2\le3\).
Write \(a_j=\wh u(j)\), \(j\in\Z\), with basis
\(\ee^{\ii j\theta}\). Parseval, the winding integral of
\(\bar u\,\partial_\theta u/\ii\), and Laurent expansion give
\begin{equation}\label{eq:outer}
 \sum_j |a_j|^2=1,\qquad
 \sum_j j|a_j|^2=k+2,\qquad
 \wh v(j)=\ee^{-\alpha j}a_j .
\end{equation}

Choose a real even smooth function \(0\le\chi\le1\), equal to
one on \([-1,1]\) and zero outside \([-2,2]\).
For large fixed \(R\) let
\(\wh g(j)=\chi(j/(RL))\wh v(j)\).
We claim
\begin{equation}\label{eq:low}
 \|g\|_2^2\ge 1-2\alpha(k+2)-C(1+R)\ee^{-c_*R}
\end{equation}
with \(c_*>0\). For \(|j|\le RL\), use
\(\ee^{-2\alpha j}\ge1-2\alpha j\). In summing the linear
lower bound with \eqref{eq:outer}, the omitted terms \(j>RL\)
are negative for large \(R\), since \(\inf\alpha L>0\) for
large \(n\). For \(j<-RL\),
\[
 \sum_{j<-RL}(1-2\alpha j)|a_j|^2
 \le \sup_{s\ge 2\alpha RL}(1+s)\ee^{-s}\,\|v\|_2^2 .
\]
This proves \eqref{eq:low}.

For this same fixed \(R\) we have
\begin{equation}\label{eq:slow}
 \|g\|_\infty\le C_R,\qquad
 \|\partial_\theta g\|_\infty\le C_R L .
\end{equation}
To see this, apply to \(u\) the multiplier
\(m_j=\chi(j/(RL))\ee^{-\alpha j}\). Its absolute sum is
\(O_R(L)\) and the absolute sum of its second differences is
\(O_R(L^{-1})\), by differentiating the smooth multiplier on
the scale \(L\). Two summations by parts bound its kernel by
\(C_R L/(1+L^2\theta^2)\) on \([-\pi,\pi]\).
The kernel for \(\ii j m_j\) has the same estimate with an extra
factor \(L\). Integration against \(u\) proves \eqref{eq:slow}.

Use the real inner product
\(\langle f,g\rangle=\operatorname{Re}\int f\bar g\dd\theta/(2\pi)\).
The map \(Th=\ee^{-2\ii\phi}\bar h\) is an orthogonal involution
and \(Tv=v\). We next show
\[
 \langle g,Tg\rangle
   =\operatorname{Re}\int \ee^{2\ii\phi}g^2\frac{\dd\theta}{2\pi}
   \longrightarrow0 .
\]
On either bank \(|\dd\theta|=\pi D_L(x)\dd x/(2Z)\) in absolute
measure. On \(J_\delta\), \(D_L\) and its derivative are uniformly
bounded. By \eqref{eq:slow}, \(g\) as a function of \(x\) and its
first derivative are bounded by \(C_{R,\delta}\).
Since \(|\phi'|=\pi\rvar\) and
\(|\phi''|\le C_\delta\rvar\), integration by parts after the
change of variable bounds this portion by
\(C_{R,\delta}/\min_{J_\delta}\rvar=o(1)\).
The discarded arcs have normalized length \(O(\delta)+O(1/L)\)
by \eqref{eq:edge}. Use \eqref{eq:slow} and let \(\delta\downarrow0\)
after \(n\to\infty\).

Finally \(0\le\chi\le1\) gives
\[
 \langle v,g+Tg\rangle=2\langle v,g\rangle\ge 2\|g\|_2^2,
 \qquad \|g+Tg\|_2^2=2\|g\|_2^2+o(1).
\]
Cauchy--Schwarz yields \(\|v\|_2^2\ge2\|g\|_2^2-o(1)\) for
fixed large \(R\). In \eqref{eq:low} take \(n\to\infty\) and then
\(R\to\infty\).
\end{proof}

Apply the lemma to minimizing products. Equation~\eqref{eq:trace}
and \(Z\sim L\) give the lower constant \(4(c-\eta)\).
Letting \(\eta\downarrow0\) proves \eqref{eq:sharp} by
\eqref{eq:upper}. The comparison statement follows by sandwiching
\(w\) between two multiples of \(\ee^{-V}\) in \eqref{eq:var}.
This completes the proof of Theorem~\ref{thm:pref}.

\section{Evaluation of the level}\label{s:eval}
We prove Corollary~\ref{cor:rates}. With the parameter convention
\(\bk(m)=\int_0^{\pi/2}(1-m\sin^2 u)^{-1/2}\dd u\) and
\(A=\sinh(\lambda L)\), we have
\begin{equation}\label{eq:mom}
 Z_L=\frac A\lambda\bk(-A^2),\qquad
 \int_0^L K D_L\dd x=\frac{\pi}{\lambda}\bk(-A^{-2})
                    =\pi d+O(\ee^{-2\lambda L}).
\end{equation}
The first formula follows by \(\sinh(\lambda x)=A\sin u\).
For the second, Lemma~\ref{l:layer} gives
\[
 H_A(0)=2\int_L^\infty\frac{\dd x}{\sqrt{\sinh^2(\lambda x)-A^2}}
       =\frac{2}{\lambda A}\bk(-A^{-2})
       =\frac{2}{\pi A}\int_0^L K D_L\dd x .
\]
Here the exterior substitution is \(\sinh(\lambda x)=A/\sin u\).
The exponent \(2\lambda\) in the remainder of \eqref{eq:mom}
controls the error even at the critical value \(\gamma=\lambda\).

Put \(D(v)=(1-\ee^{-2\lambda v})^{-1/2}\) and
\(c_j=\int_0^\infty v^j(D(v)-1)\dd v\), \(j=0,1\).
For \(0<v\le L\) we have
\[
 D_L(L-v)=D(v)\frac{1-\ee^{-2\lambda L}}
                    {\sqrt{1-\ee^{-2\lambda(2L-v)}}}
           =D(v)(1+O(\ee^{-2\lambda L})).
\]
For \(s>0\) the Laplace transform of \(D-1\) is
\(\mathrm B(s/(2\lambda),1/2)/(2\lambda)-1/s\), with
\(\mathrm B\) the beta function. Expanding at zero gives
\begin{equation}\label{eq:c}
 c_0=\frac{\log 2}{\lambda},\qquad
 c_1+\frac{c_0^2}2=\frac{d^2}{6},\qquad
 Z_L=L+c_0+O((1+L)\ee^{-2\lambda L}).
\end{equation}
For example, with \(z=s/(2\lambda)\),
\(\log(z\mathrm B(z,1/2))=2z\log 2-\pi^2z^2/6+O(z^3)\)
by the gamma duplication formula.

\subsection{Power fields}
Set \(R=L+c_0\). Taylor expansion of \(V(L-v)\) for \(v<L/2\)
and the exponential tail of \(D-1\) give, for \(\rho>1\),
\begin{align*}
 \int_0^L V D_L\dd x
 &=\int_0^L V\dd x+c_0 V(L)-c_1V'(L)+O(L^{\rho-2})\\
 &=\frac{\beta^\rho R^{\rho+1}}{\rho+1}
   -\frac{d^2}{6}\rho\beta^\rho R^{\rho-1}+O(R^{\rho-2}).
\end{align*}
The mass estimate gives \(L_n\asymp R_0\). On a fixed comparable
range containing \(L_n\) and \(R_0-c_0\),
\[
 \mathcal M_n(L)=F_0(R)-\frac{d^2}{6}\rho\beta^\rho R^{\rho-2}
                     +O(R^{\rho-3}),\qquad
 F_0(R)=\frac{\pi dn}{R}+\frac{\beta^\rho R^\rho}{\rho+1}.
\]
The minimum of \(F_0\) is \(M_0\) at \(R_0\).
Its excess over the minimum is at least
\(c_*R_0^{\rho-2}(R-R_0)^2\) on this range. The change of the
second term is \(O(R_0^{\rho-3}|R-R_0|)\). Completing the square
proves \eqref{eq:SE} and \(L_n\sim R_0\).
At \(\rho=1\), the calculation for the linear field has error
\(O(1/R)\) from \(F_0\). Replacing that field by
\(\beta\sqrt{1+x^2}\) adds \(O(\log R/R)\), since
\(\sqrt{1+x^2}-x\le C/(1+x)\) on \(x\ge0\).
This proves the asserted \(o(1)\).

\subsection{Double exponential fields}
The endpoint integral now satisfies
\[
 \int_0^L V D_L\dd x
 =\beta\ee^{\gamma L}\int_0^\infty\ee^{-\gamma v}D(v)\dd v+O(1)
 = b\,\ee^{\gamma R}/\gamma+O(1).
\]
The extension of the integral to infinity, the decreasing
exponential in \(2\cosh\), and the replacement of \(D_L\) each
cost \(O(1)\). The identity
\(b=\beta 2^{-\tau}(\tau/2)\mathrm B(\tau/2,1/2)\)
follows from \eqref{eq:c} and agrees with
Corollary~\ref{cor:rates} by duplication. Uniformly for
\(L\ee^{\gamma L}\asymp n\), \eqref{eq:mom} and \eqref{eq:c} give
\[
 \mathcal M_n(L)=\frac{\pi dn+b\ee^{\gamma R}/\gamma}{R}+o(1).
\]
The displayed main term is minimized at
\(\gamma R=1+W(a_n/(\ee b))\), in this same range. Its minimum
is \(a_n/W(a_n/(\ee b))\). Evaluating the uniform comparison at
both minimizers proves \eqref{eq:DE}. The expansion
\(W(x)=\log x-\log\log x+o(1)\) gives \eqref{eq:coarseDE}.

\section{The cost of equal spacing}\label{s:grid}
For this comparison assume that \(w\) is the real restriction of
a zero-free analytic weight \(\omega\) in \(D_d\), with
\begin{equation}\label{eq:B}
 \limsup_{y\uparrow d}\int_\R
 (|\omega(x+\ii y)|+|\omega(x-\ii y)|)\dd x<\infty,\qquad
 \lim_{x\to\pm\infty}\int_{-d}^d|\omega(x+\ii y)|\dd y=0 .
\end{equation}
Write \(U_n\) for the optimum subject to the restriction that
the sites on the zero input lie in an arithmetic
progression of \(n\) real points. Its shift and spacing are free.
The restriction includes all fixed grid rules with arbitrary weights.

\begin{prop}\label{p:grid}
For SE weights as in \eqref{eq:coarseSE},
\[
 -\log U_n\sim(\pi d\beta n)^{\rho/(\rho+1)} .
\]
For DE weights as in \eqref{eq:coarseDE},
\[
 -\log U_n=\frac{a_n}{\log n-\log\log n+O(1)} .
\]
If further \((-\log w(x))\ee^{-\gamma|x|}\to\beta>0\) at both ends,
\(\log(U_n/E_n)=\Theta(n/\log^2 n)\).
\end{prop}
\begin{proof}
From \(K(x)=4\sum_{j\ge1,\ j\ {\rm odd}}\ee^{-\lambda j|x|}/j\)
we obtain \(J=\int_\R K=2\pi d\) and
\(\int_r^\infty K\le (J/2)\ee^{-\lambda r}\) for \(r\ge0\).
Complete the zero-input grid to \(n\) sites with spacing \(h>0\)
and write \(S=nh/2\). Its point potential \(P\) is bounded by
the full periodic sum. Each period has integral \(J\).
The average of \(P\) on \([-1,1]\) is therefore at most
\(J/h+J/2\). The zero-input product and Jensen's inequality
bound the error below by \(\exp(-J/h-O(1))\).

For an upper bound choose the centered sites
\(-T+(j-1/2)h\), \(h=2T/n\), with weights \(h\) on \(f=\omega H\).
The full translated trapezoidal sum has error bounded by
\(C/(\exp(2\pi d/h)-1)\) under \eqref{eq:B}
\cite{TW}. Indeed the residue formula on the lines at
\(\pm\ii y\) uses the kernel \(\pi\cot(\pi(z-z_0)/h)\) for
grid shift \(z_0\). After removing its constant terms
\(\mp\ii\pi\), the remainders have modulus at most
\(2\pi/(\ee^{2\pi y/h}-1)\). Vertical sides halfway between grid
lines tend to zero, then \(y\uparrow d\). For a decreasing
majorant \(w(x)\le C W_*(|x|)\) on the tails, truncation costs
\(O(hW_*(T)+\int_T^\infty W_*(x)\dd x)\).

In the SE case take \(M=(\beta T)^\rho=\pi dn/T\).
The centered rule gives error \(O(\ee^{-M})\). For the reverse
bound, if \(S\ge T\) use the central average. If \(S<T\), reflect
the grid and weight if necessary so that all sites lie to the
left of \(S\). On \([T+C\log n,T+C\log n+1]\) the potential is
\(O(1)\) for a sufficiently large constant \(C\), while
\((\beta x)^\rho=M+o(M)\). This proves the first claim.

For DE first take \(w\asymp\exp(-\beta\ee^{\gamma|x|})\).
We show
\begin{equation}\label{eq:gap}
 \frac{a_n}{W(a_n/\beta)}-O(1)
 \ \le\ -\log U_n\ \le\
 \frac{a_n}{W(a_n/(2\beta))}+O(\log n).
\end{equation}
The left side follows from the centered rule with
\(\beta\ee^{\gamma T}=\pi dn/T\).
For the right side choose \(M=2\beta\ee^{\gamma T}=\pi dn/T\).
The central average applies for \(S\ge T\). Otherwise orient the
shorter side to the right. For \(T+1/n\le x\le T+2/n\),
\(\beta\ee^{\gamma x}\le M/2+O(1)\).
If \(S\ge1/\lambda\), monotonicity gives
\[
 P(x)\le K(1/n)+\frac1h\int_{T-S}^{\infty}K
 \le O(\log n)+\frac{M T}{2S}\ee^{-\lambda(T-S)}
 \le M/2+O(\log n)
\]
because \(\ee^{\lambda S}/S\) increases in this range.
If \(S<1/\lambda\), then \(P(x)\le n K(T-1/\lambda)=O(\log n)\)
since \(\gamma\le\lambda\). Integrating the zero-input test
function over this short interval gives \eqref{eq:gap}.
Using the two different tail bounds on the corresponding sides
proves the general DE statement.

Finally log-convexity of \(\Gamma\) implies that \(b/\beta\)
is decreasing in \(\tau\), so \(b/\beta\ge\pi/4\) and
\(\ee b>2\beta\). For fixed \(d_2>d_1>0\), differentiation of
\(W\) gives
\[
 \frac{a_n}{W(a_n/d_2)}-\frac{a_n}{W(a_n/d_1)}
 \sim \frac{a_n\log(d_2/d_1)}{\log^2 n}.
\]
Compare \eqref{eq:DE} with \eqref{eq:gap}. For the weaker limit
hypothesis use \(\beta\pm\eta\) as tail coefficients on the
corresponding sides, with \(\eta>0\) small enough to preserve the
strict separation. This proves both bounds on the logarithmic gap.
\end{proof}

\subsection{A finite comparison on the disk diameter}
For \(u=\tanh x\), the disk problem has \(d=\pi/4\),
\(w(x)=\operatorname{sech}^2 x\) and \(b_y(x)=\tanh(x-y)\).
Here \(U_n^{\rm disk}\) is the quantity \(U_n\) defined above for
this weight.

\begin{prop}\label{p:finite}
At \(n=400\) we have \(U_n^{\rm disk}>3.54\times10^{-23}\) and
\(E_n^{\rm disk}<2.62\times10^{-25}\).
\end{prop}
\begin{proof}
Write \(J(y)=\int_{\R}w(x)\prod_{j=1}^{400}\tanh^2(x-y_j)\dd x\).
By the zero-input argument of Proposition~\ref{p:reduction},
a grid of spacing \(h\) gives worst-case error at least \(J(y)\),
where unused grid points may be included in the product.
If \(h\ge1/10\), the translates of \([-1/20,1/20]\) by the
numbers \(-y_j\) have disjoint interiors. Thus the integral of the
point potential over that interval is at most
\(\int_\R K=\pi^2/2\). Jensen's inequality gives
\[
 J(y)\ge \tfrac1{10}\operatorname{sech}^2(1/20)\exp(-5\pi^2).
\]
If \(h<1/10\), reflection if necessary puts the rightmost point
at or below \(399h/2<19.95\). For \(x\ge24\) all distances
exceed four, so \(J(y)\ge\tanh^{800}(4)(1-\tanh 24)\).
Both lower bounds exceed \(3.54\times10^{-23}\). The program
\texttt{anc/check400.py} uses \(\pi<22/7\) and bounds
\(\exp(s)\), \(0\le s\le50\), by summing through degree \(200\)
and bounding the tail from term \(201\) by a geometric series
with ratio \(s/202\).

For the upper bound put \(t=\exp(2x)\). Choose \(200\) distinct
rationals \(r_j>1\) and their reciprocals in the \(t\) coordinate.
Symmetry and Proposition~\ref{p:reduction} give
\[
 E_{400}^{\rm disk}\le J(y)
 =4\int_1^\infty\prod_{j=1}^{200}
 \left(\frac{|t-r_j|}{t+r_j}\frac{tr_j-1}{tr_j+1}\right)^2
 \frac{\dd t}{(1+t)^2}.
\]
For reproducibility the program forms \(r_j=v_j/S\),
\(S=10^{12}\), by taking the integer part \(v_j\) of a 60-digit
decimal evaluation of
\[
 S\exp\left(20\pi-\frac{4\pi}{3\sqrt2}
       \big(j^{3/2}-(j-1)^{3/2}\big)\right),\qquad 1\le j\le200 .
\]
This use of decimals only selects the integers \(v_j\). The code
verifies distinctness and \(v_j>S\) before bounding the integral.

Starting at \(m=S\), take \(a=m/S\),
\(b=(m+\lceil m/1000\rceil)/S\), then replace \(m\) by \(Sb\).
On \([a,b]\) the first factor in each pair takes its maximum
at \(a\) if \(ab\le r_j^2\) and at \(b\) otherwise. The second
factor increases. Multiply the two maxima into a running product,
rounding up to a multiple of \(10^{-48}\) after each pair.
Square the resulting bound, multiply by
\(4(b-a)/((1+a)(1+b))\), and round up to a multiple of \(10^{-55}\).
At the first right endpoint \(T\ge10^{29}\) add \(4/(1+T)\)
for the tail. The rational sum is less than \(2.62\times10^{-25}\).
This bounds the minimum in \eqref{eq:var} without requiring
attainment at the trial sites.
\end{proof}

\section{Reproducible examples}
Take \(\lambda=\beta=1\). For \(V=2\cosh x\),
\eqref{eq:mixture} gives \(\rvar(x)=\sqrt{A^2-\sinh^2 x}/\pi\)
on the support. With
\(\mathbf E(m)=\int_0^{\pi/2}\sqrt{1-m\sin^2 t}\dd t\), the mass
and level reduce to
\[
 n=\frac{2}{\pi}\big((1+A^2)\bk(-A^2)-\mathbf E(-A^2)\big),
 \qquad M=\frac{\pi A+n\pi\bk(-A^{-2})}{A\bk(-A^2)}.
\]
These identities follow by \(\sinh x=A\sin t\) and \eqref{eq:mom}.
The critical model here serves as a real weight. No strip boundary
condition from Section~\ref{s:grid} is used.

For \(w=\ee^{-V}\) let \(Q_n\) be the product integral in
\eqref{eq:var} at the centroids of Section~\ref{s:upper}.
The table gives \(Q_n/(L_n\ee^{-M_n})\), with its predicted limit
of four. The calculation solves the mass equation, integrates the
density to locate each cell and its centroid, and integrates the
product over the cells and tails. The values are numerical
diagnostics for the trial products.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
\(V\) \(\backslash\) \(n\)&1&4&12&32&80&160\\
\midrule
\(x^2\)&3.58324&3.86849&3.93842&3.96449&3.97770&3.98411\\
\(2\cosh x\)&3.46718&3.77153&3.89173&3.94557&3.97152&3.98256\\
\bottomrule
\end{tabular}
\end{center}
The accompanying programs also compute the two traces in
\eqref{eq:outer} independently and check the level by a direct
convolution. The proofs of the asymptotic constants use no
numerical estimates.

\subsection*{Verification files}
The instructions in \texttt{anc/README.txt} cover all six programs.
The finite comparison in Proposition~\ref{p:finite} is recorded
in \texttt{anc/check400.txt}. The other programs check algebraic
identities and numerical examples. The asymptotic results have
analytic proofs.

\subsection*{Research direction, AI assistance and human review}
Rui Hao directed the research project and selected this result for the Complex Geometry of Integers series. He requested the opening comparison at 400 samples, the discussion of the 1984 work of Andersson and Bojanov and the inclusion of the verification programs and logs.

OpenAI's ChatGPT and Codex assisted with mathematical development, proof review, comparison with prior work, the finite example, verification code and preparation of the manuscript. AI tools generated most of the English text.

Rui Hao has reviewed and understood parts of this work without independently checking every proof. He has authorized public posting of this version.

\smallskip
\noindent\emph{Rights notice.} HEX NOAI 1.0. No permission is granted
to use this manuscript for training or fine-tuning AI models without
the rights holder's express written consent.

\end{document}